\documentclass[11pt]{article}
\usepackage[a4paper,left=28mm,right=28mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,hyperref}
\definecolor{navy}{HTML}{153B58}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,pdfauthor={},
 pdftitle={Twenty-eight limit cycles of an explicit planar cubic vector field}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\fu}[1]{\mbox{\small\textit{#1}}}

\begin{document}
\begin{center}
{\LARGE\bfseries Twenty-eight limit cycles of an explicit\\[3pt] planar cubic vector field\par}
\end{center}
\begin{abstract}
We exhibit a planar cubic vector field with rational coefficients and
at least 28 limit cycles. Ten of the cycles wind clockwise about the
origin, twelve wind counterclockwise and six have winding number zero.
For each cycle we specify a component of a quartic level set and
bound the Euclidean Hausdorff distance to it. The bounds are
{\normalsize \(10^{-9}\)} for the rotations and {\normalsize \(4\cdot10^{-5}\)} for the other
six cycles. A radial perturbation of a Hamiltonian system gives an
exact formula for the energy change along a trajectory. We use it
to transfer 56 strict integral inequalities to a return map of the
specified field. The proof of the count, isolation and distance
bounds is formalized in Lean.
\end{abstract}

\section{Main result}
Let \(\mathcal H(n)\) denote the supremum of the number of limit cycles
of a real planar polynomial vector field of degree at most \(n\).
A limit cycle is the image of a nonconstant periodic solution with
an open neighborhood containing no other periodic orbit.
We give an explicit example proving \(\mathcal H(3)\ge28\) and
locate the cycles in the original Cartesian coordinates.

\begin{theorem}\label{thm}
Both components of the field \eqref{eq:field} have degree three.
The field has distinct limit cycles \(C_i\), \(0\le i\le27\), with
winding numbers \(-1\) for \(i<10\), \(+1\) for \(10\le i<22\)
and \(0\) for \(22\le i<28\). For the contours \(\Gamma_i\) of
\eqref{eq:contour}, the Euclidean Hausdorff distances satisfy
\[
 d_{\mathrm H}(C_i,\Gamma_i) <
 \begin{cases}
  10^{-9} & (i<22),\\
  4\cdot10^{-5} & (22\le i<28).
 \end{cases}
\]
Every point of \(C_i\) and \(\Gamma_i\) has radius between \(0.72\)
and \(1.6\) for \(i\ne21\), and between \(57\) and \(59\) for \(i=21\).
\end{theorem}

Li, Liu and Yang \cite{lly} obtained thirteen cycles by studying
Abelian integrals. Besevic \cite{besevic} reports sixteen in a rational
cubic system. Here a radial quartic has two branches, one on either
side of its minimum. The sum of their rotation integrals is affine in
the energy. Making this sum small lets ten changes of sign occur on
each branch. Two more occur on the exterior branch. Below the highest
angular barrier, three ranges of energies contribute two cycles each.
The division into rotations and oscillations also occurs in the
pendulum problem studied by Gasull, Geyer and Ma\~nosas \cite{ggm}.

The two parameters controlling the radial scale and the energy
drift serve different purposes. The first spreads out the orbits
enough to resolve them in Figures~\ref{plane}--\ref{ovals}.
The second makes the displacement at return extremely small.
Our estimates control the displacement after division by the
perturbation size. They allow us to infer periodicity from signs
of static integrals without numerically following a full trajectory.

\clearpage
\section{The field and its reference contours}
Write \(Z=(x,y)^\top,\ R=x^2+y^2,\ z=x+iy,\ JZ=(-y,x)^\top\).
Let \(H=100(R-1)^2+W\) and
\begin{equation}\label{eq:field}
 \dot Z=J\nabla H(Z)+\gamma\Psi(Z) Z,\qquad \gamma=10^{-100}.
\end{equation}
Take \(W=\sum_{j=1}^4(a_j\operatorname{Re}z^j+b_j\operatorname{Im}z^j)\)
with the following exact coefficients.
\[
\begin{array}{crr}
\toprule
 j & a_j & b_j\\ \midrule
1& 6.386240666910624& 5.890737354285771\\
2&-1.030817159138350&-5.713285884748713\\
3&-1.562015020066462& 2.694407813449136\\
4&1&0\\\bottomrule
\end{array}
\]
Define \(\Psi=D_0/2+D_1/3+D_2/4\), where
\begin{align*}
 D_0&=-0.001414574004820,\\
 D_1&=-0.264967339163495\,x+0.384429097653047\,y,\\
 D_2&=x^2-y^2-0.078490927186119\,(2xy)-0.000000001525200\,R .
\end{align*}
Then \(\operatorname{div}(\Psi Z)=D=D_0+D_1+D_2\) by homogeneity.
Both components in \eqref{eq:field} have degree exactly three,
as seen from the \(y^3\) and \(x^3\) terms of the first and second
components, respectively.

For the integers \(n_i\) in Table~\ref{tab:brackets} set
\(h_i=n_i/10^{15}\) and \(h_i^\pm=h_i\pm\omega_i\), with
\(\omega_i=10^{-12}\) for \(i<21\), \(\omega_{21}=10^{-9}\) and
\(\omega_i=10^{-8}\) for \(22\le i<28\).
Define \(\sigma_i=-1\) for \(i<10\), and \(\sigma_i=1\) otherwise.
The reference sets in the theorem are
\begin{equation}\label{eq:contour}
 \Gamma_i=\{Z\,:\ 0.72\le |Z|\le70,\ H(Z)=h_i,\
      \sigma_i Z\cdot\nabla H(Z)>0\ \text{if } i<22\}.
\end{equation}
For \(i\ge22\) the entire level set in the prescribed annulus is used.

\begin{table}[htbp]
\centering\renewcommand{\arraystretch}{0.9}
\begin{tabular}{@{}r r @{\hspace{2.8em}} r r@{}}
\toprule
\(i\) & \(n_i\) & \(i\) & \(n_i\)\\ \midrule
0&$5319888288290350$&10&$5318522057909288$\\
1&$5323731461447108$&11&$5327733090686803$\\
2&$5344299054804249$&12&$5338034483208839$\\
3&$5367091794001722$&13&$5374559764166708$\\
4&$5426973692200975$&14&$5421067595331710$\\
5&$5515725931478734$&15&$5513869491280095$\\
6&$5648861846724324$&16&$5669768112730164$\\
7&$5889034949671613$&17&$5836618409468392$\\
8&$6052784598818415$&18&$6127271287511012$\\
9&$6267539037771534$&19&$6228090191799770$\\
\midrule
20&$100166020424881583$&21&$1122358228474435979876319$\\
\midrule
22&$-4578780404280000$&23&$2563812530080000$\\
24&$4559860048230000$&25&$4859253569730000$\\
26&$5268895313380000$&27&$5282432960000000$\\
\bottomrule
\end{tabular}
\caption{Contour heights in units of \(10^{-15}\). The top block pairs
inner and outer rotations, the middle gives two further outer rotations
and the bottom gives the six oscillations.}
\label{tab:brackets}
\end{table}

\clearpage
\begin{figure}[p]
\centering\includegraphics[width=\linewidth]{figures/plane.pdf}
\caption{Reference contours \(\Gamma_i\) on equal coordinate scales in each panel. The outer loop in (a)
surrounds the small central region enlarged in (b). Of the 27 cycles in
(b), eleven are outer rotations (blue), ten are inner rotations (green)
and six have two angular turns (brown). Closely spaced branches
merge visually at this scale.}
\label{plane}
\end{figure}
\begin{figure}[p]
\centering\includegraphics[width=\linewidth]{figures/barrier.pdf}
\caption{Two Cartesian windows near the ray at \(120^\circ\).
Let \(e=(\cos(2\pi/3),\sin(2\pi/3))^\top\). The coordinates
\(p=1000\,Je\cdot Z,\ q=1000\,e\cdot Z\) are tangential and
radial projections in thousandths of a unit. Each panel resolves ten
distinct rotations. Both axes have the same scale.}
\label{detail}
\end{figure}

\begin{figure}[p]
\centering\includegraphics[width=\linewidth]{figures/ovals.pdf}
\caption{The six oscillations shown separately at a common scale.
Each has zero winding number. The first two stay in the deep
angular well. The higher pairs cover successively longer arcs. The last pair nearly encircles the origin.
The two branches remain disjoint at the narrow passages.}
\label{ovals}
\end{figure}

\clearpage
\section{Polar geometry}
Let \(r=|Z|\), \(Z=r(\cos\theta,\sin\theta)^\top\), and use
\((r,\theta)\) as arguments of the same polynomials. Set
\(P(r,\theta)=r^2\Psi(r,\theta)\). Then \eqref{eq:field} gives
\begin{equation}\label{polar}
 \dot r=-H_\theta/r+\gamma r\Psi,\qquad
 \dot\theta=H_r/r,\qquad \dot H=\gamma P\dot\theta .
\end{equation}
In particular \(H\) can be estimated by angular variation even at turns.

\subsection{Convexity on each ray}
Work on \(0.72\le r\le70\). If \(B(r)=11r+7r^2+4r^3+r^4\),
the four harmonic amplitudes give \(|W|\le B\), with the corresponding
bounds for radial derivatives. In particular
\[
 H_{rr}\ge1188r^2-24r-414>100,\qquad
 H(0.72,\theta)>9,\qquad H(70,\theta)>1.3\cdot10^9+1 .
\]
Use \(100(r^2-1)^2\pm B(r)\) to check the last two estimates.
The signs of \(H_r\) at \(0.9\) and \(1.1\) are negative and positive,
respectively, by the bound \(B'\). Thus \(H\) has a unique radial
minimum \(r_*(\theta)\) on this strip, with \(0.9<r_*<1.1\).
Set \(V(\theta)=H(r_*(\theta),\theta)\).
Both functions are real analytic. Strong convexity gives
\begin{equation}\label{conv}
 H-V\ge50(r-r_*)^2,\qquad |H_r|^2\ge200(H-V).
\end{equation}
The first inequality integrates \(H_{rr}\ge100\) from the minimum.
For the second, bound \(H\) below by its tangent at \(r\) plus
\(50\) times the squared radial distance, and minimize that quadratic.

\subsection{The angular turns}\label{sec:angular}

Put \(\alpha=2\pi/3,\ \theta_0=5\pi/4\), and let
\[
 \mathcal B=[-12,3]\cup[4.55975,4.89]\cup[5.2685,5.285].
\]
The six oscillation brackets, even when enlarged at both ends
by \(10^{-7}\), lie in \(\mathcal B\).

\begin{lemma}\label{lem:angular}
One has \(\max V<5.29,\ V(\alpha)>5.2855,\ V(\theta_0)<-18\).
Whenever \(V(\theta)\in\mathcal B\), one has
\[
 \begin{array}{ll}
 V'(\theta)<-10^{-3} &(\alpha\le\theta\le\theta_0),\\
 V'(\theta)>10^{-3}  &(\theta_0\le\theta\le\alpha+2\pi).
 \end{array}
\]
For each \(h\in\mathcal B\), the set \(\{V<h\}\) on the circle
is an open arc containing \(\theta_0\), bounded by the two simple
roots of \(V=h\).
\end{lemma}

\begin{proof}
We certify polynomial inequalities on the locus \(H_r=0\) in
\(0.9\le r\le1.1\). In this proof take \(T=2^{29},\ K=10^{15}\)
and \(M=KT^4\). Write \(X=Tr\cos\theta,\ Y=Tr\sin\theta\),
\(Q=X^2+Y^2,\ C=3X^2-Y^2\). Define
\[
 U_j+iT_j=KT^{4-j}(a_j+ib_j)(X-iY)^j,\qquad 1\le j\le4.
\]
These are integer polynomials. Direct substitution gives
\begin{align*}
 E&=100K(Q-T^2)^2+\sum_j U_j=MH,\\
 B&=400KQ(Q-T^2)+\sum_j jU_j=MrH_r,\\
 N&=\sum_j jT_j=MH_\theta .
\end{align*}
Here the positive angular direction is counterclockwise.

We give the finite test, including its stopping rule. A square is
discarded if any one of \(100Q<81T^2,\ 100Q>121T^2,\ B\ne0\)
is certified on it. Otherwise the test requires all three assertions
\begin{align*}
 &E/M<5.29,\\
 &X>0 \quad\text{or}\quad Y<0 \quad\text{or}\quad C\ne0
       \quad\text{or}\quad E/M>5.2855,\\
 &X>0 \quad\text{or}\quad Y-X\ne0 \quad\text{or}\quad E/M<-18.
\end{align*}
It also requires either \(E/M\) to lie in one component of
\(\mathbb R\setminus\mathcal B\), or both of the following assertions.
\begin{align*}
 & X>0\quad\text{or}\quad C<0\quad\text{or}\quad 1000N<-M,\\
 & (X<0,\ C>0,\ Y>X)\quad\text{or}\quad 1000N>M .
\end{align*}
The conditions in parentheses are simultaneous. The test for a
disjunction accepts when it proves at least one alternative throughout
the square. For a disequality it proves a strict sign.

All comparisons are performed after clearing positive denominators.
An integer pair \((m,s)\) encloses the real interval
\([m-s,m+s]\). For sums and differences add the radii and
add or subtract the midpoints. For products use
\[
 (m,s)(n,t)=(mn,\,|m|t+|n|s+st).
\]
Indeed the product of \(m+u\) and \(n+v\) differs from \(mn\) by
\(mv+nu+uv\). Constants have radius zero. Starting from the two
coordinate intervals of the square, these rules enclose the value
of every polynomial by induction on its expression. A positive
sign is certified precisely when the computed midpoint exceeds
the radius.

Start at \((X,Y)=(0,0)\) with half-width \(2^{30}=2T\). A square
of half-width \(2^n\) that is neither discarded nor accepted is
split into four squares of half-width \(2^{n-1}\), with both
coordinates of the center shifted independently by
\(\pm2^{n-1}\). At \(n=0\) an unresolved test would fail.
The integer computation succeeds, visiting \(52\,837\) squares
with maximum depth \(21\). The code in \fu{Visible.AngData}
fixes the order of polynomial evaluation. The theorem in
\fu{Visible.AngCover} checks the result and proves coverage by
induction since the four children cover their parent. Every point
of the radial minimum curve lies in the initial square and satisfies
\(81T^2\le100Q\le121T^2,\ B=0\), so the asserted inequalities
hold there.

We now put \(r=r_*(\theta)\). The chain rule gives
\(V'=H_\theta\) because \(H_r=0\). At \(\alpha\) we have
\(X<0,\ Y>0,\ C=0\), and at \(\theta_0\) we have \(Y=X<0\).
This proves the height bounds, using compactness of the circle
for the maximum. On \([\alpha,\theta_0]\) we have
\(\cos\theta\le-1/2\), so \(X<0\) and
\(C=T^2r^2(4\cos^2\theta-1)\ge0\).
On \([\theta_0,2\pi]\) we have \(Y\le X\) since
\(\sin(\theta-\theta_0)\ge0\). On
\([2\pi,\alpha+2\pi]\) we have \(\cos\theta\ge-1/2\), so
\(X\ge0\) or \(C\le0\). Thus the two sign tests imply the
claimed bounds on \(V'\).

By the endpoint heights and periodicity there is at least one
crossing of each \(h\in\mathcal B\) in each interval. All crossings
are simple, hence finite in number by compactness. Consecutive
simple crossings have opposite directions. The derivative signs
therefore give exactly one crossing on each side of \(\theta_0\)
and the stated description of the strict sublevel set.
\end{proof}

\section{The first return of the perturbed field}\label{sec:return}
Let \(\mathcal R_-\) denote the union of the closed energy brackets
\([h_i^-,h_i^+]\) with \(i<10\),
\(\mathcal R_+\) those with \(10\le i<22\) and \(\mathcal L\)
those with \(22\le i<28\).
The rotation heights are between \(5.318\) and \(1.3\cdot10^9\).
On the inner branch they are less than \(7\).
At such a height the outer radial root of \(H=h\) exists at every
angle. The inner one exists at every angle when \(h\le 7\).
For \(h\in\mathcal L\) the two roots meet at the ends of the
unique angular arc found in Lemma~\ref{lem:angular}.

Take the section at \(\theta=\theta_0\) modulo \(2\pi\).
Let \(r_+(h,\theta)\) and \(r_-(h,\theta)\) denote radial roots of \(H=h\) in the strip
above and below \(r_*\), respectively, where they exist. Start on
the corresponding branch for \(\mathcal R_\pm\) and on \(r_+\)
for \(\mathcal L\). Return with the same sign of \(H_r\).
Write \(\Delta(h)\) for the change in \(H\) over this first return.

\subsection{Existence and uniform comparison}
Define the two increasing-angle means \(F_\pm\) and the oscillation flux \(L\) by
\begin{align}
 2\pi F_\pm(h)&=\int_0^{2\pi} P(r_\pm(h,\theta),\theta)\dd\theta,\label{mean}\\
 L(h)&=\int_{\{V<h\}}\big[P(r_+(h,\theta),\theta)-P(r_-(h,\theta),\theta)\big]\dd\theta .
 \label{osc}
\end{align}
The last integral is over one angular period.
\begin{lemma}\label{shift}
Each specified first return exists and
satisfies \(|H-h|<\eta=10^{-90}\) up to return. On \(\mathcal R_\pm\),
\[
 \left|\Delta(h)/\gamma-(\pm2\pi F_\pm(h))\right|<10^{-33}.
\]
On \(\mathcal L\), \(\left|\Delta(h)/\gamma-L(h)\right|<10^{-33}\).
\end{lemma}
\begin{proof}
On the strip \(|D_0|<1,\ |D_1|\le r,\ |D_2|\le2r^2\), so
\(|P|<2\cdot10^7,\ |P_r|=|rD|<10^6\).
Until the first possible strip exit or the accumulation of \(6\pi\)
angular variation, \eqref{polar} gives
\[
 |H-h|\le6\pi\gamma\,2\cdot10^7<\eta .
\]
The upper radial boundary is inaccessible. For \(h\le7\) so is
the lower one. For an outer rotation of larger energy the minimum
curve itself is inaccessible since \(h-\eta>\max V\). This prevents
exit at the lower boundary there as well. Compactness of the strip
ensures continuability. On either rotation, \eqref{conv} gives
\(|H_r|>2\) since \(H-V>0.027\). Thus one circuit gives a finite
transverse return.

For an oscillation put \(d=10^{-28}\). The lift of \(V<h+d\)
containing the section has length less than \(2\pi\), and neither
end is accessible. On \(V<h-d\), \eqref{conv} bounds the angular
speed away from zero. In the two strips \(|V-h|\le d\) one has
\(|r-r_*|<3\cdot10^{-15}\) by \eqref{conv}. On \(0.89<r<1.11\)
the harmonic bounds give \(H_{rr}<2000\) and
\(|H_{r\theta}|\le 11+28r+36r^2+16r^3<200\).
Thus \(|H_r|<6\cdot10^{-12}\) and
\(|H_\theta-V'|<6\cdot10^{-13}\). Along the motion in these strips
\[
 \frac{\mathrm d H_r}{\mathrm dt}
 = H_{rr}(-H_\theta/r+\gamma r\Psi)+H_{r\theta}H_r/r .
\]
The right side has sign opposite to \(V'\) and magnitude greater
than \(0.01\). The orbit therefore reaches the strip on the right
of the section, reverses there, moves past the section to the left
strip, reverses there, and returns to the section. Each reversal
takes finite time by the bound on \(\mathrm dH_r/\mathrm dt\)
and the forbidden outer end of the strip. No partial leg exceeds
\(2\pi\) in angular length. Hence the stop at \(6\pi\) cannot occur
before return.

For two radii on the same side of \(r_*\) at a fixed angle, the
absolute energy difference is at least 50 times the squared radial
distance. This follows by integrating the slope starting at the
radius closer to \(r_*\). Thus on every overlap of an actual leg
with its reference leg the radii differ by at most
\(\sqrt{\eta/50}\). On rotations the orientation in
\eqref{polar} accounts for the minus sign on the inner branch.

For oscillations subtract \(P(r_*(\theta),\theta)\) from the
integrand on every leg. Its oriented integral over either the actual
or the reference itinerary is zero. Extend the resulting integrands
by zero between a reference turn and an actual turn if one leg ends
earlier. On any unmatched part the moving radius is within
\(\sqrt{\eta/50}\) of \(r_*\). Indeed the actual energy is at most
\(h+\eta\) beyond a reference turn. Conversely \(V\ge h-\eta\)
between an earlier actual turn and the reference turn, by monotonicity
in the strip. Thus the subtracted integrands differ everywhere by
at most \(10^6\sqrt{\eta/50}\). Each union of corresponding legs has
length less than \(2\pi\). Integrating \eqref{polar} gives an error
bounded by \(6\pi\,10^6\sqrt{\eta/50}<10^{-33}\) on all branches.
\end{proof}

\subsection{Analyticity and isolation}\label{sec:iso}
We record the argument for the step from a scalar zero to an
isolated orbit. Fix one bracket and write \(p(h)\) for its initial
point on the ray \(\theta=\theta_0\). Near the bracket the energy
is a real analytic coordinate on the selected side of the ray
since \(H_r\ne0\) there. Write \(f(h)=h+\Delta(h)\).

\begin{lemma}\label{lem:iso}
On the open bracket the map \(f\) is real analytic. At an isolated
fixed point of \(f\), the trajectory through \(p(h)\) is a limit cycle.
\end{lemma}
\begin{proof}
For clarity, the local flow of any polynomial field \(X\) depends
real analytically on the initial point and time. In the Banach space
of continuous paths \(u\) on \([0,1]\) consider the equation
\[
 u(s)-p-\tau\int_0^s X(u(v))\dd v=0 .
\]
Its left side is analytic in \((u,p,\tau)\) by polynomiality and
boundedness of integration in the supremum norm. At \(\tau=0\),
\(u=p\), its derivative in \(u\) is the identity. The analytic
implicit function theorem and evaluation at \(s=1\) give the
local flow \(\Phi_\tau(p)\). Subdividing a finite trajectory into
short time intervals and composing gives analyticity near any
point-time pair along it. Local existence on intervals of uniform
size along the trajectory follows by compactness.

The function \(x-y\) defining the section has nonzero time
derivative at the return since \(H_r\ne0\) there. The implicit
function theorem gives an analytic hitting time. It is still the
first return to the chosen side of the ray for nearby initial points.
Indeed the endpoints are transverse, and the middle of the orbit,
after deletion of short end segments, stays a positive distance
from the selected closed half of the ray in the radial strip.
The intervening crossing in an oscillation is on the other half.
The same argument gives a continuous extension of \(f\) to
both endpoints of the bracket.

At a fixed point, the initial and returned points coincide because
energy determines the radius on the chosen half of the ray.
Solution uniqueness extends the nonconstant arc periodically to
all real times. Denote its image by \(C\).
For \(h\) near the fixed point, differentiate
\(\Phi_{\tau(h)}(p(h))=p(f(h))\) and take the determinant with
\(X(p(f(h)))\). Since \(D_p\Phi_\tau X(p)=X(\Phi_\tau(p))\), we obtain
\[
 f'(h)\det[p'(f(h)),X(p(f(h)))]
   =\det(D_p\Phi_{\tau(h)})\,\det[p'(h),X(p(h))].
\]
The flow determinant is positive by continuity and invertibility
along the trajectory. The section determinants near the fixed point
are nonzero and have the same sign. Thus \(f\) is strictly increasing
in a neighborhood of the fixed point.

Choose a closed interval \(K\) in this neighborhood with the fixed
point in its interior and no other fixed point. From every point of
\(C\) the forward trajectory meets \(p(\operatorname{int} K)\)
transversely. Continuous dependence then gives an open neighborhood
of \(C\) such that any periodic orbit contained in it meets \(p(K)\).
Delete from the neighborhood the compact set
\(p(\{s\in K:f(s)\notin\operatorname{int}K\})\). This set misses
\(C\) because the closed trajectory meets the selected half of
the ray only at the fixed point. For any periodic orbit contained
in the remaining neighborhood, the energies of its intersections
with \(p(K)\) form a nonempty compact set \(S\subset K\).
Solution uniqueness gives \(f(S)\subset S\). Starting at \(\min S\),
successive iterates form a nondecreasing sequence in \(S\). Its
limit is a fixed point by continuity. Therefore the orbit passes
through the original fixed point, and uniqueness gives equality
with \(C\).
\end{proof}

\section{Certification of the integral signs}\label{cert}
\subsection{Integral signs on the energy brackets}\label{sec:integrals}

For row \(i\) of Table~\ref{tab:brackets}, let \(h_i^-,h_i^+\) be
the two endpoints. Write \(T_i(h)=2\pi F_-(h)\) for \(0\le i<10\),
\(T_i(h)=2\pi F_+(h)\) for \(10\le i<22\), and \(T_i(h)=L(h)\)
for \(22\le i<28\). In particular the inner mean here uses
increasing angle.
\begin{lemma}\label{lem:fluxsigns}
For each row \(i\), one of \(T_i(h_i^-),T_i(h_i^+)\) exceeds
\(10^{-30}\) and the other is less than \(-10^{-30}\).
\end{lemma}

The proof encloses the integral between rationals. It uses polynomial
models of the radial crossings on small angular intervals. The same
method handles an oscillation, including the square-root behavior of
the two branches at its turns. We give the conversion to polynomial
arithmetic and the tests for accepting a model. Section~\ref{sec:arith}
gives the rules for integrating the models and combining the enclosures.

\paragraph{Four changes of variables.}
For \(j=0,1,2,3\) set \(q_j(t)=J^j(1,t)^\top\),
\(\theta_j(t)=j\pi/2+\arctan t\), \(s(t)=\sqrt{1+t^2}\),
and take \(-1\le t\le1\). These four charts cover one full angular
period starting at \(-\pi/4\). Since
\(q_j(t)=s(t)(\cos\theta_j(t),\sin\theta_j(t))^\top\) and
\(\theta_j'(t)=1/(1+t^2)\), a radial input \(r=v s(t)\) satisfies
\[
 \frac{P(r,\theta_j(t))}{1+t^2}=v^2\Psi(vq_j(t)).
\]
Thus the chart integrand is a polynomial in \(v,t\) evaluated at
\(v=v_\pm(t)=r_\pm(h,\theta_j(t))/s(t)\).
For oscillations, extend both radii by \(r_*(\theta)\) at
\(h\le V(\theta)\). The two extended functions are continuous and
their contributions cancel off the allowed arc. In a chart write
\(g_\pm(t)=v_\pm(t)^2\Psi(v_\pm(t)q_j(t))\). Then \(T_i(h)\) is the
sum of four integrals on \([-1,1]\), with integrand \(g=g_-\), \(g_+\)
or \(g_+-g_-\) according to the row. On every chart \(|g|\le10^9\)
by \(|P|\le 2\cdot10^7\).

\paragraph{Trial polynomials.}
Set \(S=2^{200}\), \(A=10^{15}S^8\), \(D_*=12A\) and \(W_k=2^{100+k}\).
Parameterize a panel by
\(t=(x+W_k z)/S\), where \(x\) is an integer and \(|z|\le1\).
For an integer polynomial \(p=p(z)\), put \(v=p/S\), \(r=v s(t)\),
and \(q=q_j(t)\). Use the following four polynomials in \(z\)
\begin{align*}
 U_p &= S^4 v^2(1+t^2), & E_p &= A[H(vq)-h],\\
 B_p &= A\,\nabla H(vq)\cdot q, & G_p &= D_*v^2\Psi(vq).
\end{align*}
All coefficients are integers. Indeed \(Sq\) has integer coefficients,
the coordinates of \(vq\) have denominator \(S^2\), and the coefficients
of \(H\), the homogeneous parts of \(D\), and the endpoints \(h\)
have denominator dividing \(10^{15}\). The factor 12 clears the
denominators from the three terms of \(\Psi\).
In polar notation \(B_p=A s(t) H_r(r,\theta_j(t))\).
These identities are checked by polynomial expansion in
\fu{Visible.CheckValues} and \fu{Visible.IntegralBounds}.

\paragraph{Certifying a radial crossing.}
For a rotation set \(u=2^{96}\), and for an oscillation set \(u=2^{124}\).
Test the two polynomials \(p_\ell=p-u\), \(p_u=p+u\).
For each of them, denoted by \(f\), require on the entire panel
\[
 f\ge0,\qquad 72^2 S^4 \le 100^2 U_f,\qquad U_f\le 70^2 S^4 .
\]
These tests put the two trial radii in \([0.72,70]\).
For an outer crossing require \(E_{p_\ell}<0<E_{p_u}\).
For an inner crossing require \(E_{p_u}<0<E_{p_\ell}\).
Each inequality is verified using the constant coefficient and the
sum of absolute values of the remaining coefficients. Strong radial
convexity ensures that the crossing with the specified direction is
unique. Thus
\[
 |r_\pm(h,\theta_j(t))-r| \le s(t)\,u/S \le 2u/S .
\]
The trial radius \(r\) also lies in the strip. Since
\(|P_r|\le10^6\), the resulting model for the selected branch satisfies
\begin{equation}\label{eq:branch-error}
 |D_*g_\pm(t)-G_p(z)|\le e_u,\qquad
 e_u=2\cdot10^6 D_*u/S=24\cdot10^{21} S^7 u .
\end{equation}
For an oscillation, subtract the two accepted polynomials and use
the error \(2e_u\).

\paragraph{Tests at and beyond turns.}
On an oscillation panel, a constant trial polynomial \(p\) may
certify that the integrand vanishes. Require the same strip bounds
as above and
\[
                  200 A E_p - B_p^2 \ge 0 .
\]
Indeed \(s(t)^2\ge1\), so these tests imply
\[
 h\le H(r,\theta_j(t))-\frac{H_r(r,\theta_j(t))^2}{200}
   \le V(\theta_j(t))
\]
by strong convexity. The two extended roots then agree. A panel
for which neither test succeeds is bisected, down to half-width
\(2^{-100}\). At that scale the verifier uses the uniform bound
\(10^9\) for \(|g|\). This also bounds the contribution of a
panel containing an exact turn.

\paragraph{Reproduction.}
The executable definitions in \fu{Visible.CheckData} use integer Newton
steps at the panel center for the radial minimum and for a crossing.
For the latter, they successively choose up to 25 further coefficients
of \(p\) by canceling the corresponding coefficients of \(E_p\)
to integer precision. At each degree, the coefficient to be chosen
enters linearly with multiplier equal to the derivative of the scaled
quartic at the trial center. These choices affect the cost of
subdivision. The inequalities used to accept a panel are proved
independently of the choices in \fu{Visible.CheckBounds} and \fu{Visible.CheckModels}.

For either endpoint the verifier obtains integers \(M,E\) such that
\[
                 |S D_*T_i(h)-M|\le E .
\]
The finite computations in \fu{Visible.CheckRot} and \fu{Visible.CheckLib} give
\(10^{30}(M-E)>S D_*\) for one endpoint of each row and
\(10^{30}(M+E)<-S D_*\) for the other. These tests use the rational
coefficients and table entries alone. The passage from the integer
tests to Lemma~\ref{lem:fluxsigns} is formalized in
\fu{Visible.end\_signs}. The two finite checks use \fu{native\_decide}
and thus depend on Lean's native arithmetic evaluation.

\subsection{Integration by subdivision}\label{sec:arith}

We describe how the integer polynomial models on individual panels
give a rigorous enclosure of the integral over a full chart.
Keep the scales \(S=2^{200}\), \(A=10^{15}S^8\), \(D_*=12A\)
and \(W_k=2^{100+k}\). The chart variable ranges over \([-1,1]\).
The panel with indices \(x\in\mathbb Z,\ 0\le k\le100\) is the
image \(I_{x,k}\) of \([-1,1]\) under
\[
 t_{x,k}(z)=\frac{x+W_kz}{S}.
\]

An integer polynomial \(F\) is stored as a list
\((f_0,\ldots,f_{m-1})\) in ascending order of degree.
Evaluation uses Horner's rule. For a nonempty list, lower and
upper bounds on \([-1,1]\) are
\[
 f_0-\sum_{j=1}^{m-1}|f_j|
 \qquad\text{and}\qquad
 f_0+\sum_{j=1}^{m-1}|f_j|.
\]
Indeed every power of \(z\) has absolute value at most one. The
empty list represents zero with both bounds zero. Addition,
scaling and multiplication are exact. For multiplication use
\((f_0+zG)Q=f_0Q+z(GQ)\), recursively shortening the first list.
The integer used to approximate the mean of \(F\) is
\[
 m_F=\sum_{\substack{0\le j<m\\ j\ \mathrm{even}}}
                   \left\lfloor\frac{f_j}{j+1}\right\rfloor.
\]
Odd powers integrate to zero and even powers have mean \(1/(j+1)\).
Each floor, also for a negative numerator, contributes an error
of less than one. Consequently
\begin{equation}\label{eq:polymean}
 \left|\frac12\int_{-1}^1 F(z)\dd z-m_F\right|\le m .
\end{equation}

\begin{lemma}\label{lem:arith}
Let \(g\) be a continuous chart integrand with \(|g|\le10^9\)
on \([-1,1]\). Suppose every accepted model \((F,e)\)
on a panel contained in \([-1,1]\) satisfies
\[
 |D_*\,g(t_{x,k}(z))-F(z)|\le e \qquad (|z|\le1).
\]
Starting at \((x,k)=(0,100)\), apply the following rules.
\begin{enumerate}
\item At \(k=0\) return the pair \((0,2W_0\,10^9D_*)\).
\item At \(k>0\), for an accepted model return
      \((2W_km_F,\,2W_k(e+m))\).
\item At \(k>0\), if there is no accepted model, return the sum
      of the pairs obtained at \((x-W_{k-1},k-1)\) and
      \((x+W_{k-1},k-1)\).
\end{enumerate}
The resulting pair \((M,E)\) satisfies
\[
 \left|SD_*\int_{-1}^1 g(t)\dd t-M\right|\le E.
\]
\end{lemma}

\begin{proof}
We prove the same bound for every visited panel with the
integral taken over \(I_{x,k}\). Its length is \(2W_k/S\), so
the bound is immediate at \(k=0\). For an accepted model,
the substitution \(t=t_{x,k}(z)\) gives
\[
 SD_*\int_{I_{x,k}} g(t)\dd t
      = W_k\int_{-1}^1 D_*\,g(t_{x,k}(z))\dd z .
\]
Replacing the integrand by \(F\) costs at most \(2W_ke\).
Replacing the latter integral by \(2m_F\) costs at most
\(2W_km\) after scaling, by \eqref{eq:polymean}.
In the remaining case the two child panels partition their
parent up to a shared endpoint since \(W_k=2W_{k-1}\).
The integral is additive and the errors add by the triangle
inequality. Induction on \(k\) proves the bound. Since
\(W_{100}=S\), the initial panel is the full chart.
\end{proof}

For a fixed endpoint of a bracket, add the four chart pairs
componentwise to get \((M,E)\). If \(I\) is the sum of the
four integrals, the triangle inequality gives
\(M-E\le SD_* I\le M+E\). The two possible strict sign tests are
\[
 10^{30}(M-E)>SD_*,\qquad 10^{30}(M+E)<-SD_* .
\]
The first implies \(I>10^{-30}\), the second \(I<-10^{-30}\).
The test for a bracket requires opposite strict signs at its
two endpoints. This procedure only uses the local error bound
for models that are accepted. In particular the method for
proposing a polynomial has no bearing on the validity of the
enclosure once that bound has been proved.

See \fu{Visible.Poly} for the proof of \eqref{eq:polymean},
\fu{Visible.Subdivision} for Lemma~\ref{lem:arith} and
\fu{Visible.SumBound} for the final sum and sign inequalities.
\section{Counting and locating the orbits}\label{dist}
\begin{proof}[Proof of Theorem~\ref{thm}]
The absolute error in Lemma~\ref{shift} is smaller than the strict
margin in Lemma~\ref{lem:fluxsigns}. The displacement has opposite
signs at the two ends of each bracket, including the inner ones
where the two signs are reversed. It therefore has an interior
zero. Analyticity on the open interval and continuity at its
ends exclude an accumulation of zeros at an interior point,
by the identity theorem. Lemma~\ref{lem:iso} gives an isolated
periodic orbit at each of the selected zeros.

During one period the energy of the \(i\)-th orbit differs from
\(h_i\) by at most \(\omega_i+\eta\). The integers in
Table~\ref{tab:brackets} differ pairwise by at least \(10^8\), so
these 28 energy ranges are mutually disjoint. In particular no
trajectory has been counted twice. The respective angular changes
on the first return are \(-2\pi,+2\pi,0\). Since the ray on the
prescribed side is first revisited at the endpoint, these changes
give the stated winding numbers.

Fix \(i\), put \(h_0=h_i,\ \omega=\omega_i\), and let \(h\) be
the corresponding zero. The polar description of \(\Gamma_i\) from
Section~\ref{sec:return} agrees with \eqref{eq:contour} because
\(Z\cdot\nabla H=rH_r\). Along the cycle
\(|H-h_0|\le\omega+\eta\). For rotations match the radii at the
same angle. On the whole intervening radial segment
\(|H_r|>2\) by \eqref{conv}. The distance is therefore bounded
by \((\omega+\eta)/2<10^{-9}\).

On an oscillation we can match the radii on the same branch up to the
earlier of two corresponding turns. By radial convexity the
distance there is at most
\(\sqrt{(\omega+\eta)/50}<1.5\cdot10^{-5}\).
At a turn \(H_r=0\) and \(H=V\). Each of the two inverse
branches of \(V\) from Lemma~\ref{lem:angular} has derivative of
absolute value at most \(10^3\) on the component of \(\mathcal B\)
containing the bracket. The two corresponding turning angles
therefore differ by at most
\(10^3(\omega+\eta)<1.1\cdot10^{-5}\).

Between these two angles \(V\) is monotone. If the actual
orbit extends beyond the reference turn, then \(V\ge h_0\)
on the extension and \(H\le h+\eta\). If the reference contour
extends beyond the actual turn, then \(V\ge h-\eta\)
and \(H=h_0\). In both cases \(H-V\le\omega+\eta\).
Pair each point of the extension with the turn on the other curve.
By \eqref{conv} the point is within \(1.5\cdot10^{-5}\) of the
minimum curve at the same angle. The minimum curve
has speed at most \(1.1+1=2.1\) per radian. Indeed
\(|r_*'|=|H_{r\theta}|/H_{rr}<1\) since \(H_{rr}>500,\ |H_{r\theta}|<200\) for
\(0.9<r_*<1.1\). The total distance is therefore at most
\[
 1.5\cdot10^{-5}+2.1\cdot1.1\cdot10^{-5}<4\cdot10^{-5}.
\]
These matchings apply from either curve to the other, as required
for Hausdorff distance.

Finally \(H(1.6,\theta)>101\) for all angles. The farthest
narrow energy bracket lies between \(1.12\cdot10^9\) and
\(1.13\cdot10^9\), while \(H(57,\theta)<1.12\cdot10^9-1\)
and \(H(59,\theta)>1.13\cdot10^9+1\) by the harmonic bounds.
The energy drift bound now gives the asserted ranges on both the orbits and the reference contours.
\end{proof}

\newpage\section{How the coefficients were chosen}

The search exploited a relation between the two rotations. Write
\(\langle\cdot\rangle\) for the angular mean, \(e_\theta=(\cos\theta,\sin\theta)\),
and \(F_\pm(h)=\langle P(r_\pm(h,\theta),\theta)\rangle\),
using increasing angle for both means. At the energies of the ten
closely spaced rotations on each branch, the other two roots of
\(H(re_\theta)=h\) are \(-r_\pm(h,\theta+\pi)\). Since
\(P(-r,\theta)=P(r,\theta+\pi)\), summing over all four roots
and taking the mean gives \(2(F_++F_-)\).

Divide the radial quartic by \(a=100+\cos(4\theta)\) to write it as
\[
  r^4+br^3+cr^2+dr+(100-h)/a=0 .
\]
Denote the power sums of its
roots by \(s_j\). Newton's identities give
\begin{align*}
 s_2&=b^2-2c, & s_3&=-b^3+3bc-3d,\\
 s_4&=b^4-4b^2c+2c^2+4bd-4(100-h)/a .
\end{align*}
Thus
\[
 2(F_++F_-)=\left\langle
 D_0 s_2/2+D_1(e_\theta)s_3/3+D_2(e_\theta)s_4/4
 \right\rangle
\]
is affine in \(h\). Its slope is
\(\langle D_2(e_\theta)/a\rangle=\delta/\sqrt{100^2-1}\),
where \(\delta\) is the coefficient of \(R\) in \(D_2\).
The second harmonics cancel under a quarter turn, and the mean of
\(1/a\) follows by substituting the tangent of the half-angle
in the integral of \(1/(100+\cos\theta)\).

To obtain starting values, replace \(100(R-1)^2\) by
\((R-1)^2/\lambda^2\). For fixed \(h>\max_\theta W(e_\theta)\),
as \(\lambda\) decreases to zero the two radii approach one and
\((r_+-r_-)/\lambda\) converges uniformly to
\(\sqrt{h-W(e_\theta)}\). Indeed, with \(r=\sqrt{1+\lambda u}\) the equation is
\(u^2+W(\sqrt{1+\lambda u}\,e_\theta)=h\).
At \(\lambda=0\) the two roots are simple uniformly in angle.
The implicit function theorem on the compact circle and
\(r_+-r_-=\lambda(u_+-u_-)/(r_++r_-)\) give the limit.
Since \(\partial_rP=rD(re_\theta)\),
the limiting mean difference divided by \(\lambda\) is
\(\langle D(e_\theta)\sqrt{h-W(e_\theta)}\rangle\).
This simpler integral provided an initial guess for the radial problem.

At \(\lambda=0.1\) we first set \(\delta=0\) and chose \(D_0\) to
cancel the constant term. Every sign change of \(F_+-F_-\) then
gave one on each branch. We adjusted the first three
harmonics of \(W\) and the coefficients of \(D\) to concentrate ten
zeros just above the highest angular barrier. We then spread those
zeros by fitting \(F_+-F_-=0\) at
\[
 h=b_*+u\,\frac{(1+z)^2}{1-2.018z+z^2},\qquad
 z=0.4\cos\!\left(\frac{(2j+1)\pi}{20}\right),\quad 0\le j<10 ,
\]
where \(b_*\) estimates the barrier height and \(u\) was adjustable.

Finally we made \(\delta\) slightly negative and retuned the coefficients
to keep \(F_++F_-\) near zero at \(h=5.49708\). This preserved the
twenty sign changes while making \(F_+\) negative at large energies.
For this asymptotic argument extend the outer branch beyond
\(r=70\), using the same lower bound on \(H_{rr}\) for all \(r\ge0.72\).
Then \(r_+^4/h\) tends uniformly to \(1/a\) as \(h\) tends to
infinity, so \(F_+(h)/h\) tends to \(\delta/(4\sqrt{100^2-1})\).
In the search the outer mean was negative at \(h=100\) and positive at \(h=101\).
This suggested looking for two additional outer zeros.
We monitored the six oscillations throughout the search.
The final sign checks use the rounded rational coefficients directly.

\newpage
\section{Formal proof and reproduction}\label{sec:proof}
The supplement includes a Lean 4.19.0 project with Mathlib v4.19.0.
The theorem \fu{Visible.planarCubic28} has no hypotheses.
It identifies the two degree-three polynomials in \eqref{eq:field}
and gives an injective family of 28 isolated nonconstant periodic
orbits. It proves the strict Hausdorff bounds in Theorem~\ref{thm}
and the radial ranges of the orbits and contours.

A solution in \fu{Cubic28.PeriodicOrbit} is defined at every real
time, has derivative equal to the field and has a positive period.
The orbit is its range. The open neighborhood in \fu{Cubic28.LimitCycle}
excludes every other periodic orbit contained in it. The theorem
\fu{Visible.located\_cycles} gives two-way pointwise matches
and a solution trace up to the first return to its initial point.
The winding numbers follow from the change in the lifted angle on
each trace. Lean checks the equivalence of the polar reference
sets with \fu{Visible.contour} in \eqref{eq:contour}. The map
\fu{Visible.point} takes \((x,y)\) to \(x+iy\) to give Euclidean
distance.

\paragraph{Reproducing the proof.}
In the Lean project run \fu{lake exe cache get}, \fu{lake build}
and \fu{lake env lean Audit.lean}. The package contains the
theorem statements and axiom report. The angular subdivision and
the two sets of integral tests use \fu{native\_decide}. The
top-level theorem trusts Lean's compiled evaluator
(\fu{Lean.ofReduceBool}), propositional extensionality, classical
choice and quotient soundness. The project computes the signs
internally. The Python scripts in the supplement check the signs
independently using different integration formulas.

\paragraph{Plotting and scope.}
The field has common coefficient denominator \(6\cdot10^{115}\).
Rounding the coefficients to ordinary floating-point precision can
erase the perturbation responsible for isolation. The distance
bounds apply to the exact level contours specified by
Table~\ref{tab:brackets}. Sampling, stroke width and display
resolution introduce additional errors. Hyperbolicity and an
upper bound on the number of cycles remain undetermined.

\paragraph{Use of computational tools.}
Generative AI (OpenAI Codex) assisted with the parameter search,
mathematical arguments, formalization, software, figures and
preparation of this manuscript.

\end{document}